\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=151mm,height=230mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{173B54}
\definecolor{sea}{HTML}{00695D}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdftitle={CGI 78 — Distinguishing Weighted Periodic Words from a Fixed Point and a Length Residue}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\AL}{\mathcal A}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\lcp}{\operatorname{lcp}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\Del}{\mathcal D}
\newcommand{\Uinf}{U^\infty}
\newcommand{\Vinf}{V^\infty}

\newcommand{\les}{\leqslant}
\newcommand{\ges}{\geqslant}
\numberwithin{equation}{section}
\title[CGI 78 --- Distinguishing weighted periodic words]{CGI 78 --- Distinguishing Weighted Periodic Words from a Fixed Point and a Length Residue}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-eighth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
A periodic word determines a fixed point of a composition of contracting similarities. We study recovery up to cyclic rotation from a noisy observation of this point and the exact period length modulo $P$. For two distinct primitive necklaces of cost at most $H$ each, with congruent lengths, the maximum common prefix cost over all cuts and pairs is $2H-\min(P,H)$ minus a positive deficit. With a unique cheapest letter of cost one, the largest deficit over all moduli has order $\sqrt H$. With two or more letters of minimum cost one, the deficit is $O(\log^2(2H))$ and remains unbounded. For unit costs we give an exact formula for every modulus. Strong separation translates the prefix estimates into bounds on the error radius for recovery.
\end{abstract}
\maketitle

\section{The extremal problem}

\subsection*{Two bits of length information}
In a system of eight interval maps, knowing the length of a cycle modulo
four increases the error threshold for identifying it by a factor of
$44.37$. Knowing the length modulo eight raises that factor to $473.84$.
Both comparisons use the same baseline, a single fixed point reading
with no length information.

The example uses the costs $1,4,20,42,98,164,274,356$ associated with
eight integer generators in CGI~77 \cite[Section~5]{H77}.
Place intervals of lengths $e^{-w/2}$ in this order in $[0,1]$, with
seven equal gaps and no margins at the ends. Each letter acts by the
increasing affine map onto its interval. A reading gives the fixed point
of the composition starting at an unspecified cut of the cycle.
At budget $14$ only the first two letters, $a$ and $b$, of costs $1$ and
$4$, can occur. There are $27$ primitive cycles with $155$ possible cuts.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Length information & Closest pair of blocks & Critical radius & Gain\\
\midrule
None & $a^9ba,\ a^9b$ & $2.1192\times10^{-6}$ & $1$\\
Modulo $4$ & $a^6ba^4,\ a^6b$ & $9.4032\times10^{-5}$ & $44.37$\\
Modulo $8$ & $bbaaa,\ bbaab$ & $1.0042\times10^{-3}$ & $473.84$\\
\bottomrule
\end{tabular}
\end{center}
The first pair has lengths $11$ and $10$, so the residue modulo four
separates it. The next pair has lengths $11$ and $7$. Its repetitions
agree for $13$ letters of total cost $16$. The last pair has equal
lengths, so even the exact length gives the same worst-case threshold
as the residue modulo eight. Section~\ref{sec:points} certifies the
rounded values. A closed error ball must have radius strictly below
the threshold.

\subsection*{Cost and length}
A periodic sequence has two natural sizes when the letters have different
costs. Its least period counts letters. The cost of that period measures
the logarithmic contraction of its cylinder in a similarity model.
We impose a budget on the second size and a congruence on the first.

Let $\AL$ be a finite alphabet with at least two letters and let
$w:\AL\to[1,\infty)$ have minimum one. For a nonempty word $U$ put
\[
 |U|=n,\qquad \wt(U)=\sum_{i=0}^{n-1} w(U_i),\qquad
 U^\infty=UU\cdots .
\]
A word is primitive if it is no proper power. A necklace is a rotation
class of words, with the direction retained. For positive integers $H,P$
define
\begin{equation}\label{defL}
 L(H,P)=\max_{U,V}\ \wt\bigl(\lcp(\Uinf,\Vinf)\bigr),
\end{equation}
where $\lcp$ denotes the longest common prefix, of cost zero if empty.
Both words are primitive, represent distinct necklaces, and satisfy
\[
 \max\{\wt(U),\wt(V)\}\les H,\qquad |U|\equiv |V|\pmod P.
\]
All rotations are allowed. We take $H$ large enough for the family to be
nonempty. Write
\[
 B(H,P)=2H-\min(P,H),\qquad \Del(H,P)=B(H,P)-L(H,P).
\]
Constants below may depend on the alphabet and the costs.

\begin{theorem}\label{main}
For all sufficiently large $H$, uniformly over integers $P\ges1$,
\begin{equation}\label{mainbound}
 1\les\Del(H,P)\les C\bigl(1+\min\{P,\sqrt H,(H-P)_+\}\bigr),
 \qquad x_+=\max\{x,0\}.
\end{equation}
If exactly one letter has cost one, put $D=H-2P$. Then
\begin{equation}\label{sharp}
 c(1+D)\les\Del(H,P)\les C'(1+D)
 \qquad (0\les D\les 2\sqrt H).
\end{equation}
With this unique minimum, for every sufficiently large $H$ the largest deficit over $P$ has
order $\sqrt H$, even if only even moduli are allowed.
\end{theorem}

\begin{theorem}\label{tied}
If at least two letters have cost one, then
$\Del(H,P)=O(\log^2(2H))$ uniformly in $P$. For $1\les P<H$, put $r=H-P$
and define
\begin{equation}\label{arith}
 E(r,P)=\min_{1\les m\les r}\{2(r-m)+\gcd(m,P)+1\}.
\end{equation}
For $H/2<P<H$ we have
\[
 \tfrac14 E(r,P)\les \Del(H,P)\les E(r,P).
\]
Even with tied minima the deficit is unbounded.
If every letter costs one, then for all integers $H\ges3$ and $P\ges1$,
\begin{equation}\label{unit}
 \Del(H,P)=
 \begin{cases}
 E(H-P,P),&1\les P<H,\\
 1,&P\ges H.
 \end{cases}
\end{equation}
\end{theorem}

The classical theorem of Fine and Wilf \cite{FW} bounds the number of
common letters for given periods $n,m$ by $n+m-\gcd(n,m)-1$ when the two
sequences differ. Equality constraints on positions also underlie
graph approaches to periodicity, including the work on partial words
in \cite{BBS}. Here every position is specified. The freedom to choose
both periods under two cost constraints changes the extremal problem.
A word attaining the classical bound can contain too many expensive
letters for the budget. For instance, with binary costs $1$ and $4$
and periods $17$ and $12$, the longest possible overlap has $27$ letters.
The minimum cost of the longer block is $38$ at this overlap and only
$26$ at an overlap of $26$ letters. The ancillary program
\texttt{example.py} checks all $2^{12}$ shorter blocks. An overlap of
at least $17$ forces the longer block. The proof of Theorem~\ref{main} permits a
shorter overlap to control their number. Theorem~\ref{tied} separates
this cost from the arithmetic restriction on the two periods.

\section{Two estimates and a construction}

\subsection{The cost of a common prefix}
Write $n=|U|\ges m=|V|$, $u=\wt(U)$, $v=\wt(V)$, and let $S$ be the
common prefix cost. Put $g=\gcd(n,m)$. If the common prefix has fewer than
$n$ letters then $S\les H-1$. Otherwise $U$ begins with $V$ and
$U$ is the length-$n$ prefix of $\Vinf$. The two periods are unequal and
$n-m$ is a positive multiple of $P$. Fine and Wilf give at most
$n+m-g-1$ common letters. The first $n+m$ letters of $\Uinf$ are $UV$,
so the missing suffix costs at least $g+1$. Thus
\begin{equation}\label{basic}
 S\les u+v-g-1,\qquad u-v\ges n-m,\qquad
 S\les 2H-(n-m)-g-1 .
\end{equation}
These bounds give $\Del\ges1$. The argument uses the cost of letters
in their actual order and applies to real weights.

\subsection{Equal lengths and small moduli}
Choose distinct letters $a,b$ with $w(a)=1$ and $w(b)=1+\beta$, $\beta\ges0$.
Let $N=\lfloor H-2\beta\rfloor$. The two words
\[
 b a^{N-1},\qquad b a^{N-2} b
\]
have distinct multiplicities of $b$, cost at most $H$, and a common prefix
of length $N-1$. They are primitive for $N\ges3$ since the second word has
one circular run of $b$'s and one of $a$'s. Therefore
\begin{equation}\label{equal}
 L(H,P)\ges H-O(1)
\end{equation}
for all $P$. For $P\les\sqrt H$ set $t=\lfloor H-P-w(b)\rfloor$.
The words $a^t b a^P$ and $a^t b$ are primitive and their repetitions
share $a^t b a^t$. Hence $\Del(H,P)\les P+O(1)$ in this range.

\subsection{A short orbit segment}
The following construction also gives the exact unweighted overlap
for unequal primitive periods.

\begin{lemma}\label{sparse}
Let $n=m+P$, $g=\gcd(m,P)$ and $g<\ell\les m$. There exist binary
primitive words $U,V$ of lengths $n,m$ with common periodic prefix of
length at least $n+m-\ell$, provided $n\ges2\ell$.
The number of occurrences of $b$ in $V$ is at most $m/\ell$ and in $U$
at most $(n+m)/\ell$. The conclusion also holds for $\ell=g+1$
without the condition $n\ges2\ell$.
\end{lemma}

\begin{proof}
On $\Z/m\Z$ let $R i=i+P$, with representatives $0,\ldots,m-1$.
One of the $g$ orbits of size $m/g$ visits
$I=\{m-\ell,\ldots,m-1\}$ at least $\ell/g$ times.
It visits $I$ at least twice. The least cyclic gap $y$ between
successive visits in that orbit satisfies
\[
 1\les y\les \frac{m/g}{\ell/g}=\frac m\ell .
\]
Choose consecutive visits $s$ and $t=R^y s$ realizing this gap.
Write $b$ at $R s,R^2 s,\ldots,R^y s$ and $a$ elsewhere to obtain $V$.
If $f$ is the indicator of the marked positions, then
\begin{equation}\label{diff}
 f(Ri)-f(i)=\mathbf 1_{\{s\}}(i)-\mathbf 1_{\{t\}}(i).
\end{equation}
Every translation fixing $V$ fixes the unique positive entry in
\eqref{diff}. Hence $V$ is primitive.

Take $U$ to be the first $n$ letters of $\Vinf$. Its number of marked
letters is at most $\lceil n/m\rceil y\les(n+m)/\ell$.
After the first $n$ positions the comparison for the next $m$ positions is
between $V_i$ and $V_{Ri}$. They agree outside $I$ and differ somewhere
inside it. The two sequences are distinct and share at least
$n+m-\ell$ letters. If $U$ had a proper period dividing $n$, that period
would be some $d\les n/2$. Under $n\ges2\ell$, the overlap is at least
$d+m$. For $\ell=g+1$ use $g\les n/2$ to obtain an overlap of at least
$d+m-1$. In either case Fine and Wilf force agreement everywhere.
\end{proof}

\begin{proof}[Proof of the uniform estimate in Theorem~\ref{main}]
Set $K=\lceil\sqrt H\rceil$, $\ell=2K+2$ and
$C_0=\lceil\beta\rceil+2$. If $H-P\les (C_0+6)K$, use \eqref{equal}.
Otherwise choose
\[
 m\in\{H-P-C_0K,\ H-P-C_0K-1\},\qquad n=m+P
\]
so that $\gcd(m,P)\les K$. The two candidate gcds are coprime divisors
of $P$. Their product is at most $P\les H$, which proves the choice.
We have $m\ges 2\ell$ for large $H$. Lemma~\ref{sparse} gives two primitive
words, each with at most $2H/\ell\les K$ marked letters. Their costs are
at most $n+\beta K\les H$ and their lengths differ by $P$. Therefore
\[
 L(H,P)\ges n+m-\ell\ges 2H-P-2C_0K-2-\ell .
\]
Together with the small-modulus bound and \eqref{equal} this proves
\eqref{mainbound}.
\end{proof}

\section{A unique cheapest letter}

A budget slightly above twice the modulus creates a trade-off. We can leave part of the budget unused and align almost
two copies of the shorter word. Using nearly the entire budget, however,
can force an expensive letter to recur many times.

\begin{proof}[Proof of \eqref{sharp}]
Choose $a,b,\beta$ as in Section~2, with $a$ the unique letter of
cost one. Fix an integer $s>2\beta$. For $0\les D\les 2\sqrt H$
put $m=P-s$ and $n=2P-s=2m+s$. For large $H$, $m>s$. Take
\[
 V=a^{m-1}b,\qquad U=VV a^s .
\]
The cost of $U$ is $n+2\beta<2P\les H$. The two occurrences of $b$ have unequal
circular spacings $m,m+s$, so $U$ is primitive. After $n$ common
letters the comparison is between $V$ and its shift by $s$.
The first discrepancy occurs at index $m-1-s$ in this comparison.
Thus $L(H,P)\ges n+m-1-s=3P-3s-1$, giving
$\Del(H,P)\les 2D+3s+1$.

For the converse put
\[
 \eta=\min_{x\ne a}(w(x)-1)>0,\qquad M=\max_{x\in\AL} w(x).
\]
Choose $0<\delta<\min\{1/(4M),\eta/32,1/4\}$.
It suffices to treat $D$ larger than a fixed constant depending on the
costs, since $\Del\ges1$. Write $e=\delta D$. Suppose an admissible
pair satisfies
\begin{equation}\label{supp}
 S\ges 2H-P-e.
\end{equation}
For large $H$, $S>H$, so \eqref{basic} applies. Since $P>e$ we must have
$n=m+P$. Thus $U$ consists of $V$ followed by the first $P$ letters of
$\Vinf$. By \eqref{supp} and $S\les u+v$,
\begin{equation}\label{excess}
 v\ges H-P-e=P+D-e,\qquad
 0\les u-v-P\les e.
\end{equation}
The second quantity is precisely the excess over unit cost of those
$P$ letters. If $m\les P$, they contain all of $V$, giving
$v\les m+e\les P+e$, a contradiction.

Write $d=m-P>0$. The first $P$ letters of $V$ cost at most $P+e$,
and the remaining $d$ letters cost at most $Md$. Since $v\les H-P$,
\begin{equation}\label{db}
 (D-2e)/M\les d\les D .
\end{equation}
In particular $q=\lceil e\rceil<d$ for large $D$.
The first $n+m$ letters of $\Uinf$ have cost $u+v\les2H-P$.
At most $q$ letters of this block are missing from the common prefix
because each costs at least one. Comparing the two sequences after the
first $n$ letters gives
\begin{equation}\label{back}
 V_i=V_{(i-d)\bmod m}\qquad(0\les i<m-q).
\end{equation}

Since $d\les D\les2\sqrt H$ and $P\ges H/3$ for large $H$, we have
$q<d<P=m-d<m-q$. Primitivity and $m>1$ guarantee a letter different from $a$.
If its index $j$ lies in the last $q$ positions, then
$i=j+d-m$ lies in $[d-q,d)$ and $i<m-q$, so \eqref{back} places
the same letter at $i$. From any earlier index we may subtract $d$
repeatedly until reaching $[0,d)$. Starting at the resulting index
$i_0$, we may add $d$ as long as the new index is less than $P$,
since $P=m-d<m-q$. All these positions contain the same letter.
Since $P\ges H/3$ for large $H$ and $D^2\les4H$, the first $P$
letters have excess at least
\[
 \eta\left\lfloor\frac P d\right\rfloor
 \ges \eta\left(\frac{H}{3D}-1\right)
 \ges \eta\left(\frac D{12}-1\right)>e
\]
for large $D$, contradicting \eqref{excess}. For each large $H$,
the interval $\sqrt H\les H-2P\les2\sqrt H$ contains choices of $P$
of both parities. This gives the asserted sharp order.
\end{proof}

\section{Tied minimum costs}

For this section let $a,b$ be distinct letters of cost one.
The following binary realization will also cover periods that divide
one another.

\begin{lemma}\label{exact}
For $n>m\ges1$ two binary primitive words of lengths $n,m$ can attain a
common periodic prefix of length $n+m-\gcd(n,m)-1$.
\end{lemma}
\begin{proof}
For $g=\gcd(n,m)<m$ use Lemma~\ref{sparse} with $\ell=g+1$.
For $m\mid n$ take $V=a^{m-1}b$ and change the last $b$ of $V^{n/m}$
to $a$ to form $U$. The repetitions agree for exactly $n-1$ letters.
A proper period $d$ dividing $n$ would give $d+m-1\les n-1$,
forcing the repetitions to coincide by Fine and Wilf.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tied}]
Let $J(P)$ be the least integer such that every interval of $J(P)$
consecutive integers contains one coprime to $P$. Take $J(1)=1$.
Iwaniec's estimate for Jacobsthal's problem \cite{Iwa} gives
\[
 J(P)\ll (1+s\log(2+s))^2\ll \log^2(2P),
 \qquad s=\#\{p\text{ prime}:p\mid P\},
\]
where the second bound follows from $P\ges(s+1)!$.
If $P\ges H$ or $0<H-P<J(P)$, use equal lengths $H$ and a common
prefix of length $H-1$ as in \eqref{equal}. Otherwise choose
$m\in[H-P-J(P)+1,H-P]$ coprime to $P$.
Lemma~\ref{exact} with $n=m+P$ gives
$L(H,P)\ges2H-P-2J(P)$. This proves the uniform estimate.

Now let $H/2<P<H$. For each $1\les m\les r=H-P$, use
Lemma~\ref{exact} with $n=m+P$ to obtain the upper bound on $\Del$.
For the lower bound observe that $E(r,P)\les r+1$ by taking $m=r$.
A prefix shorter than $n$ letters therefore gives a deficit at least
$E(r,P)$. Otherwise $n=m+P$ and $m\les r<P$. The last $P$ letters
of $U$ contain all of $V$. Their excess cost satisfies
$u-v-P\ges v-m$, so $v\les(r+m)/2$. By \eqref{basic},
\[
 B(H,P)-S\ges r-v+\gcd(m,P)+1
 \ges \frac{r-m}{2}+\gcd(m,P)+1
 \ges \frac{E(r,P)}4.
\]

For the exact formula \eqref{unit}, assume that every letter costs one
and $H\ges3$. If $P\ges H$ the periods must be equal. The two blocks
in Section~2 of length $H$ attain $H-1$ common letters, the maximum
for distinct blocks of equal length at most $H$.
Now let $1\les P<H$. For every $1\les m\les r=H-P$, Lemma~\ref{exact}
realizes the overlap $2m+P-\gcd(m,P)-1$ with periods $m+P$ and $m$.
Minimizing the resulting deficit gives $\Del(H,P)\les E(r,P)$.

For the converse, taking $m=r$ gives
$E(r,P)\les\gcd(r,P)+1\les\min(r,P)+1$.
A common prefix shorter than $n$ has deficit at least $r+1$.
Otherwise $n-m=kP$ for an integer $k\ges1$. For $k\ges2$,
\eqref{basic} gives
\[
 B(H,P)-S\ges(k-1)P+\gcd(n,m)+1\ges P+2>E(r,P).
\]
For $k=1$ we have $m\les r$, $u=m+P$ and $v=m$. Now \eqref{basic}
gives $B(H,P)-S\ges2(r-m)+\gcd(m,P)+1\ges E(r,P)$.
This proves \eqref{unit} for every modulus.

To see unboundedness, choose any $h\ges2$ and distinct primes
$p_0,\ldots,p_{h-1}>h$. Set $P=\prod_{j=0}^{h-1}p_j$ and take the least
nonnegative $r$ with $r\equiv j\pmod{p_j}$ for $0\les j<h$.
Then $h\les r<P$ since $p_0\mid r$ and $r\ne0$. For $m=r-j$ with
$0\les j<h$ the gcd exceeds $h$. All other $m$ in \eqref{arith}
satisfy $r-m\ges h$. Hence $E(r,P)>h$. Taking $H=P+r$ proves the claim.
\end{proof}

\section{Separation of periodic points}\label{sec:points}

Let $\{F_x:x\in\AL\}$ be contracting similarities on $\R^d$ with ratios
$\exp(-\lambda w(x))$, $\lambda>0$. Let $K$ be their compact attractor
\cite{Hut}. Assume the sets $F_x(K)$ are pairwise disjoint.
For a word $U$ let $z_U$ be the fixed point of the composition
$F_{U_0}\circ\cdots\circ F_{U_{n-1}}$. Its address is $\Uinf$.
Consider an observation of $z_U$ at one unspecified cut, together with
the exact class of $|U|$ modulo $P$. Define $\Delta(H,P)$ as the minimum
Euclidean distance $\lVert z_U-z_V\rVert$ over the pairs in \eqref{defL}.

\begin{corollary}\label{sep}
Uniformly in $P$,
\[
 -\lambda^{-1}\log\Delta(H,P)=B(H,P)-\Del(H,P)+O(1).
\]
The largest absolute error over $P$ in replacing the left side by
$B(H,P)$ is of order $\sqrt H$ for a unique cheapest letter and $O(\log^2 H)$ for tied minima. For closed error balls, recovery of the necklace
for every admissible input is possible exactly for radii less than
$\Delta(H,P)/2$.
\end{corollary}
\begin{proof}
Put $c_0=\min_{x\ne y}\operatorname{dist}(F_x(K),F_y(K))>0$ and
$C_1=\operatorname{diam}K$. Removing a common prefix of cost $S$ leaves
points in distinct first-level pieces. Thus
\[
 c_0 e^{-\lambda L(H,P)}\les\Delta(H,P)\les C_1 e^{-\lambda L(H,P)}.
\]
For the upper bound use a pair attaining the maximum prefix cost.
The final assertion follows by disjointness below the threshold and
the midpoint of a closest pair at the threshold.
\end{proof}

\subsection*{The eight interval maps}
For the integer labels $4,6,12,18,30,42,60,72$, CGI~77
\cite[Section~5]{H77} obtains costs $w_i=\log|q_i|^2$ from diagonal
ratios $q_i$ of triangular matrices. Here we use the corresponding
contraction ratios $r_i=|q_i|^{-1}=e^{-w_i/2}$ in an explicit
one-dimensional system. The positions of the intervals are additional
data. Strong separation follows from $\sum_i r_i<0.607+0.136+6e^{-10}<1$.
Set $g=(1-\sum_i r_i)/7$. With indices starting at one, put
\[
 t_i=\sum_{j<i}(r_j+g),\qquad F_i(x)=r_i x+t_i.
\]
If the composite for $U$ is $x\mapsto r_Ux+t_U$, then $z_U=t_U/(1-r_U)$.

At $H=14$ we enumerate the $155$ primitive blocks, retaining every cut
and grouping rotations by their lexicographically least representative.
Excluding equal necklaces leaves $11\,483$ unordered pairs. Requiring
equal length residues leaves $2\,549$ pairs for $P=4$ and $1\,198$ for
$P=8$. We compare distances directly. For
$G_P=\Delta(14,P)/\Delta(14,1)$ the resulting enclosures are
\[
 44.371388148<G_4<44.371388149,\qquad
 473.841904712<G_8<473.841904713.
\]
The alternating Taylor sums through degrees $41$ and $42$ enclose
$e^{-1/2}$. Integer interval arithmetic with outward rounding at mesh
$10^{-50}$ then encloses each fixed point and distance. In each row of
the opening table the upper endpoint for the minimizing pair lies
strictly below every competing lower endpoint. In this example the threshold
for exact length information is attained for every $P\ges7$ and for
no smaller $P$. It suffices to check $1\les P\les14$, since larger
moduli distinguish all lengths under this budget.

\subsection*{Length observations}
If a layer of order $j$ returns $|U|\bmod 2j$, a nonempty finite family
of layers supplies precisely the residue modulo twice the least common
multiple of their orders. A single order $k^2$ realizes $P=2k^2$ at
$H=4k^2+2k$ in \eqref{sharp}. For fixed $P$ the separation is of order
$e^{-H}$, and for $P\ges H$ it is of order $e^{-H/2}$.
The sharp loss in \eqref{sharp} occurs between these regimes.

The result assumes prescribed similarities and a fixed observation
coordinate. It counts neither the work of calibrating the maps nor the
precision required to obtain the residue. Primitivity is essential for
a positive separation if the target retains multiplicities. The words
$a$ and $a^{1+P}$ have equal fixed points and equal length residues
once the budget admits both.

\subsection*{Reproducibility}
Run \texttt{python3 -B verify.py} in \texttt{anc/} to repeat the
interval calculation and the finite checks of the prefix bounds,
orbit construction and unit-cost formula. The directory contains the
programs and their reference outputs. The general results follow from
the proofs above.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research on recovering periodic words from geometric observations in the Complex Geometry of Integers program.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the modular orbit construction, the proof of the sharp deficit bound and the exact formula for unit costs. They also assisted with the literature review, proof checks, interval computations, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}